\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Heat profiles on the Boolean cube},
pdfauthor={Mack Grenfell (direction), OpenAI Codex (development and writing)},
pdfsubject={Continuous-time random walks, exponential rates and measured heat. No human mathematical review or peer review.},
pdfkeywords={60J27, Boolean cube, noise stability, hypercontractivity},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-3ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\textbf{#1.}}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\calH}{\mathcal H}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Heat profiles on the Boolean cube\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Start uniformly on a set of binary strings and flip each bit independently in continuous time.
We characterize the limiting exponential rates of the probability of being in a translate at time $t$.
A finite nonnegative rate $s(t)$ is admissible exactly when $t s(t)$ is concave as a function of $t^2$.
At exponential scale $n$, dimensions $d_n$ and per-bit rates $\lambda_n$ permit every such profile exactly when $\lambda_n\to0$ and $d_n\lambda_n/n\to\infty$.
One sequence of sets then suffices, with separate profiles prescribed simultaneously for each fixed nonzero translation label.
In a general finite heat model we give three readings that pass the concavity test and are attainable in pairs, yet cannot occur together.\par
\endgroup

\section{Which curves occur?}
On $\F_2^d$ let each bit flip at rate $\lambda>0$, independently of the others.
For a nonempty set $A\subseteq\F_2^d$ and a vector $z$ write
\[
 u_z(t)=\Pr\{X_t\in A+z\mid X_0\text{ is uniform on }A\}.
\]
Given dimensions $d_n$ and rates $\lambda_n$, call $s$ a \emph{profile} if there are
sets $A_n$ and translations $z_n$ such that $-n^{-1}\log u_{z_n}(t)\to s(t)$
for every $t>0$, with finite limits. Logs are natural. The index $n$ sets the
exponential scale and need not equal the dimension.
Put
\[
 \calH=\{s:(0,\infty)\to[0,\infty)\mid F_s(x)=\sqrt{x}\,s(\sqrt{x})
            \text{ is concave on }(0,\infty)\}.
\]

\begin{theorem}\label{thm}
Every profile belongs to $\calH$. For positive integers $d_n$ and positive rates
$\lambda_n$, the following statements are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Every member of $\calH$ occurs as a profile.
\item The profile $s(t)=t+1/t$ occurs.
\item $\lambda_n\to0$ and $d_n\lambda_n/n\to\infty$.
\end{enumerate}
Under these conditions one can fix sets $A_n$ and integers $k_n\to\infty$ in advance.
For any assignment of a function $s_v\in\calH$ to each nonzero finitely supported
binary sequence $v$, there are linear injections $T_n:\F_2^{k_n}\to\F_2^{d_n}$ with
\[
 -\frac1n\log u_{T_n v}(t)\longrightarrow s_v(t)
\]
locally uniformly for $t>0$ at each fixed nonzero $v$, once its support lies in the first $k_n$ positions.
The sets $A_n+T_n w$ for $w\in\F_2^{k_n}$ are pairwise disjoint. The return rate for the zero label tends to zero.
\end{theorem}
\noindent Only the maps $T_n$ depend on the assignment. No uniform convergence over the growing family of labels is required.

\topic{Idea of the proof}
A supporting line of $F_s$ gives a rate $at+b/t$. A parity condition supplies the linear term and a transition between two Hamming layers supplies the reciprocal term. To take a minimum over many such rates, we split the starting set into components. A translation selects which components can contribute appreciably to the probability. The same construction lets us prescribe a profile for every pair in a countable list of detectors.

\newpage
\section{Concavity and the two necessary scales}\label{scales}
Sa\u glam \cite[Conjecture~6.1]{sa} proposed a differential inequality for continuous-time measurements of heat.
The stronger concavity theorem of \cite[Theorem~1]{heat} applies to
$u(t)=\langle f,e^{tQ}g\rangle$ for nonnegative Euclidean unit vectors and
a real symmetric negative semidefinite matrix $Q$ with nonnegative off-diagonal entries.
When $u$ is positive, $-t\log u(t)$ is concave in $t^2$.

On the cube take $f=\ind_A/\sqrt{|A|}$ and $g=\ind_{A+z}/\sqrt{|A|}$.
Writing $S_i$ for the permutation matrix that flips bit $i$, we have
\[
 Q=\lambda\sum_{i=1}^d(S_i-I),\qquad u_z(t)=\langle f,e^{tQ}g\rangle.
\]
Each summand is symmetric negative semidefinite since $S_i$ is a symmetric involution.
All transitions have positive probability at positive times. Dividing the concavity inequality by $n$ and passing to the limit proves $s\in\calH$.
The cycle example in \cite[pp.~2--3]{heat} uses a reciprocal rate to prove sharpness of a derivative bound.
Here we ask which entire curves can be realized by translated sets on cubes.

\topic{The individual clock}
For a fixed correlation, strong small-set expansion describes extremal joint probability exponents under size constraints on two sets \cite[Theorem~4]{yac}.
Here the same two sets are observed at all times. We use the classical forward and reverse hypercontractive bounds
\cite[(1.1)--(1.2)]{rh}. Put $\rho=e^{-2\lambda t}$ and
$h=-n^{-1}\log(|A|/2^d)$. Then
\begin{equation}\label{hyp}
 h\tanh(\lambda t)\le -n^{-1}\log u_z(t)\le h\coth(\lambda t).
\end{equation}
For clarity, write $M_p(x)=(((1+x)^p+(1-x)^p)/2)^{1/p}$ on $[0,1]$.
Then
\[
 M_{1+\rho}(x)\ge\sqrt{1+\rho x^2},\qquad
 M_{1-\rho}(x)\le\sqrt{1-\rho x^2}.
\]
Indeed $(\log M_p)'=w/(1+xw)$ for $x<1$, with
$w=\tanh((p-1)\operatorname{arctanh}x)$. Concavity of $\tanh$ on the positive axis gives $w\ge\rho x$ or $w\le-\rho x$, respectively. Integrate from zero and use continuity.

Normalize two nonnegative functions of one bit to mean one. Their values are \mbox{$1\pm x$} and \mbox{$1\pm y$} in either order. Their pairing at correlation $\rho$ is $1\pm\rho xy$.
By squaring,
\[
 1+\rho xy\le\sqrt{(1+\rho x^2)(1+\rho y^2)},\quad
 1-\rho xy\ge\sqrt{(1-\rho x^2)(1-\rho y^2)}.
\]
Rescaling gives
\[
 \|f\|_{1-\rho}\|g\|_{1-\rho}\le \E[f(X)g(Y)]
 \le \|f\|_{1+\rho}\|g\|_{1+\rho}
\]
for any nonnegative functions on a uniform bit pair $(X,Y)$ of correlation $\rho$.
Here $\|f\|_p=(\E f^p)^{1/p}$. A zero function gives equality.
For independent pairs, condition on all but one pair and apply induction to the resulting power means. Their $p$th powers average to the original $p$th moments.
Start the cube walk in equilibrium. For the two indicators of density $\alpha$, the pairing is $\alpha u_z(t)$, and the products of power means are $\alpha^{2/(1\pm\rho)}$. Dividing gives \eqref{hyp}.

If $\lambda_n\ge\epsilon>0$ on a subsequence, the lower bound at time one keeps $h$ bounded there. The upper bound then caps $s(t)$ for all $t\ge1$, excluding $t+1/t$.

\topic{The total clock}
Write $R=d\lambda$. Given the number $N$ of flips, the endpoint law is independent of the duration. Under the time-$t$ law, $N$ is Poisson with mean $Rt$. The likelihood ratio for time $2t$ is $e^{-Rt}2^N$ with third moment $e^{4Rt}$. For the endpoint event $E$, H\"older gives
\[
 u_z(2t)=\E_t[\ind_E e^{-Rt}2^N]\le u_z(t)^{2/3}e^{4Rt/3}.
\]
If $R/n\le C$ on a subsequence, then $3s(2t)\ge2s(t)-4Ct$.
Taking $s(t)=t+1/t$ forces \mbox{$8(1+C)t^2\ge1$} for every $t>0$.
Since here $F_s(x)=x+1$, this proves \mbox{$1\Rightarrow2\Rightarrow3$}.

\newpage
\section{Two independent events}
A finite concave function $F$ on $(0,\infty)$ has an upper supporting line at each point, obtained by taking any slope between its one-sided derivatives.
If $F\ge0$, every such line $ax+b$ has $a,b\ge0$ by comparison at infinity and at zero.
Taking the infimum of these lines for $F=F_s$ gives
\[
 s(t)=\inf_{a,b}\{at+b/t\}.
\]
We first realize the two summands on separate blocks. Section~\ref{sec:select} then turns a union of events into a minimum over lines.

Let $L$ be an integer tending to infinity with $L\le\log n$. For now each bit flips at rate $\gamma$ with $c=\gamma L^4\to1$.
Its probability of changing value by time $t$ is $p=(1-e^{-2\gamma t})/2$.
All estimates below are uniform for $t$ in any fixed $[\tau,B]\subset(0,\infty)$ and
$a,b\in G_L=\{j/L:0\le j\le L^2,\ j\in\mathbb Z\}$.

\topic{Even parity}
Require even parity on each of $nL^3$ disjoint groups of $g=\max(1,aL)$ bits.
The density is $2^{-nL^3}$ for every $a$. Each group changes parity at rate $g\gamma$.
Given the constraints initially, the rate of satisfying them again is
\[
 -\frac1n\log\bigl(e^{-g\gamma t}\cosh(g\gamma t)\bigr)^{nL^3}
 =L^3(g\gamma t-\log\cosh(g\gamma t))=a\,c\,t+O(1/L).
\]
Indeed $g\le L^2$, $0\le\log\cosh y\le y^2/2$ and $0\le g-aL\le1$.

\topic{Complementary layers}
Take $m=2\lceil nL^9/2\rceil$ bits. Choose a positive even $D$ within two of $n\sqrt{2bL^5}$, taking $D=2$ at $b=0$. Put $m_\pm=(m\pm D)/2$.
Start at weight $m_-$ and ask for weight $m_+$, its image under complementation.
The starting density is $2^{-m}\binom{m}{m_-}$, with negative log
$O(D^2/m+\log m)=o(n)$ by Stirling, since $D=O(nL^3)$.

From any such starting string the weight increase $Y$ is the difference of independent binomials of sizes $m_+,m_-$ and parameter $p$.
We claim
\begin{equation}\label{local}
 -\frac1n\log\Pr(Y=D)=\frac{b}{ct}+O(1/L).
\end{equation}
Here $mp\asymp nL^5$. For $\theta=D/(mp)=O(L^{-2})$, using $\log(1+x)\le x$ gives
\[
 \log\E e^{\theta Y}\le mp(\cosh\theta-1)+Dp\sinh\theta
 =mp\theta^2/2+O(n/L).
\]
Subtracting $\theta D$ bounds $\log\Pr(Y=D)$ above by $-D^2/(2mp)+O(n/L)$.

For a lower bound take counts $\lfloor mp/2\rfloor\pm D/2$.
Their deviations from $m_\pm p$ are $h_\pm=\pm D(1-p)/2+O(1)$.
Both counts are feasible since $|h_\pm|/(m_\pm p)=O(L^{-2})$ and $p\to0$.
For a count $Np+h$ with $N=m_\pm$ the negative log probability is
\[
 \frac{h^2}{2Np(1-p)}+O\left(\frac{|h|^3}{(Np)^2}+\log m\right).
\]
This follows from Stirling and Taylor expansion of binary relative entropy about $p$, whose third derivative is $O(p^{-2})$ between $p$ and $p+h/N$.
The cubic error is $O(n/L)$ and $\log m=o(n/L)$. The quadratic terms sum to
\[
 \frac{D^2(1-p)}{2mp(1-D^2/m^2)}+O\left(\frac{D+1}{mp}\right)
 =\frac{D^2}{2mp}+O(n/L).
\]
Since $p=ctL^{-4}(1+O(L^{-4}))$, substituting the rounded $D,m$ proves \eqref{local}.

\newpage
\section{One set for all assignments}\label{sec:select}
Put $k=\lfloor\log_2 L\rfloor$. Use one component for each triple
\[
 (v,a,b)\in(\F_2^k\setminus\{0\})\times G_L\times G_L .
\]
There are $J=(2^k-1)(L^2+1)^2=O(L^5)$ components. Each has its own parity and weight blocks from the preceding section, and $k$ groups of $n$ control bits.
All components share one address of $\ell=\lceil\log_2 J\rceil$ bits, each repeated $n$ times.

\topic{The starting set}
Give each component a distinct address. Its event requires the repeated address to equal that word, all its own controls to vanish, its parity groups to be even and its weight block to have weight $m_-$. Leave every other coordinate free.
Let $A$ be the union of these events. They are disjoint, with densities
\[
  2^{-n(\ell+k)-nL^3}\,2^{-m}\binom{m}{m_-}.
\]
The possibly very small common factor cancels on conditioning. The remaining factors lie between $e^{-o(n)}$ and $1$ uniformly. As $\log J=o(n)$, each component has starting probability at least $e^{-o(n)}$ under the uniform law on $A$.

\topic{The translation}
Select a nonempty subset of the grid lines for each $v\ne0$.
For an input $w\in\F_2^k$, define $Tw$ block by block. It leaves all address and parity coordinates unchanged.
In each selected component $(v,a,b)$ choose a position $i$ with $v_i=1$.
The control mask, before repetition, and the bit added to every weight coordinate are
\[
 \begin{array}{c|cc}
     &\text{control mask}&\text{weight bit}\\ \hline
  \text{selected}&w+w_i v&w_i\\
  \text{unselected}&w&0 .
 \end{array}
\]
Repeat each control mask entry $n$ times. Append $k$ free coordinates carrying $w$ itself, making $T$ a linear injection.

If $w\ne0$, a point of $A\cap(A+Tw)$ would have to use the same address in both sets. A zero control mask then forces a selected component and $w=v$, since the kernel of $w\mapsto w+w_i v$ is $\{0,v\}$. The weight block is complemented, but $m_-\ne m_+$ even when $b=0$. Thus the intersection is empty. Linearity gives pairwise disjointness.

\topic{The transition probability}
Fix a starting component. Entering a different address requires at least one repeated group to change every bit and has probability at most $Jp^n$ in total.
At a fixed address any nonzero control mask has probability at most $p^n$.
The remaining contributions for $w\ne0$ come from selected components with $v=w$.
The address and controls match at time $t$ with probability
$(1-p)^{n(\ell+k)}=e^{-o(n)}$. By independence and~\eqref{local},
\begin{equation}\label{read}
 -\frac1n\log u_{Tw}(t)=
 \min_{(a,b)\ \mathrm{selected\ for}\ w}
 \left(a\,c\,t+\frac b{ct}\right)+o(1)
\end{equation}
whenever the minimum stays bounded on the compact interval. Indeed, the minimizing component alone gives a lower probability bound. Summing at most $J$ terms costs at most $\log J/n$ in rate, and the discarded mass is at most $(J+1)p^n$, whose rate tends uniformly to infinity.

For $w=0$ use any component with $a=b=0$. Taking both binomial counts equal to $\lfloor mp/2\rfloor$ leaves bounded deviations since $D=2$. The weight returns to its layer with probability $e^{-o(n)}$, and the whole return rate tends to zero.

\newpage
\topic{Choosing the lines}
Identify $\F_2^k$ with sequences supported in the first $k$ positions.
For each $w\ne0$ consider all upper supporting lines of $F_{s_w}$ whose two coefficients are at most $L$.
Round both coefficients upwards to $G_L$ and select the resulting grid lines. If none are available, select $(0,0)$ temporarily.

Fix a label and a compact interval of positive times. At $x=(ct)^2$ any line supporting $F=F_{s_w}$ satisfies $a\le F(x)/x$ and $b\le F(x)$ because $ax+b=F(x)$ and $a,b\ge0$.
These bounds are uniform on the interval for large $n$ by continuity and $c\to1$.
Hence a line supporting at $x$ is available before rounding, and every rounded line still majorizes $F$. We obtain
\[
 s_w(ct)\le \min_{(a,b)\ \mathrm{selected\ for}\ w}\left(a\,c\,t+\frac b{ct}\right)
 \le s_w(ct)+\frac{ct+1/(ct)}{L}.
\]
In particular the boundedness needed in \eqref{read} holds. Uniform continuity on a slightly larger compact interval gives convergence to $s_w(t)$.

\topic{Fitting the prescribed clocks}
There are $O(L^5)$ components. Each uses at most $nL^5$ parity bits, $O(nL^9)$ weight bits and $kn$ controls.
Including the address and free coordinates, the construction uses at most $CnL^{14}$ bits for an absolute $C$.
Under condition 3 of Theorem~\ref{thm}, choose
\[
 L=\left\lfloor\min\left\{\log n,\lambda_n^{-1/8},
      (d_n\lambda_n/n)^{1/20}\right\}\right\rfloor,
 \qquad r=\left\lfloor\frac1{\lambda_n L^4}\right\rfloor.
\]
Then $L\to\infty$, $\lambda_nL^4\to0$ and $nL^{10}/(d_n\lambda_n)\to0$.
Represent each logical bit by the parity of $r$ fresh bits.
The resulting bits flip independently at rate $\gamma=r\lambda_n$, so $c=\gamma L^4\to1$.
Eventually $CnL^{14}r\le CnL^{10}/\lambda_n\le d_n$.

Take the inverse image of $A$ under the parity map and leave excess coordinates free. Lift $Tw$ by changing the first bit in each indicated group.
This is a linear right inverse on the logical coordinates. The parity map has equal-sized fibres, so the starting law projects to the uniform law on $A$ and disjoint translates lift to disjoint translates.
For the finitely many exceptional indices take $k_n=0$ and the whole cube.
This proves Theorem~\ref{thm}.\hfill\(\square\)

\topic{Pairs of detectors}
For any countable family, prescribe the desired profile for the unordered pair $i,j$ at label $e_i+e_j$, where $e_i$ are the coordinate vectors.
These labels are distinct for distinct pairs. Fill the remaining labels arbitrarily in $\calH$.
Use $A_n+T_n e_i$ as detector $i$ once $k_n\ge i$.
By translation invariance a walk started uniformly in detector $i$ reaches detector $j$ at time $t$ with probability $u_{T_n(e_i+e_j)}(t)$.
All the sets have the same shape and size. At each finite stage the probabilities for a given starting detector still sum to at most one over the target detectors.

\section{Observations at finitely many times}\label{sec:finite}
\begin{corollary}\label{slopes}
Suppose condition 3 holds and $0<t_1<\cdots<t_j$, with $j\ge2$.
A vector of finite nonnegative limiting rates $s_i$ occurs at these times exactly when, for $x_i=t_i^2$ and $y_i=t_i s_i$,
\[
 \frac{y_1}{x_1}\ge \frac{y_2-y_1}{x_2-x_1}\ge\cdots\ge
 \frac{y_j-y_{j-1}}{x_j-x_{j-1}}\ge0 .
\]
\end{corollary}

\begin{proof}
At each $n$ the transformed rate $F$ is nonnegative and concave on $(0,\infty)$.
Its secant slopes decrease and cannot be negative. The slope from $x_1$ to $x_2$ is at most the slope from $\epsilon$ to $x_1$, hence at most $F(x_1)/(x_1-\epsilon)$ for $0<\epsilon<x_1$.
Let $\epsilon\downarrow0$ and pass to the limit at the listed times.
Conversely join the origin and data by segments and extend constantly to the right.
This gives a nonnegative concave $F$. Apply Theorem~\ref{thm} to $s(t)=F(t^2)/t$.
\end{proof}

\newpage

\topic{Homogeneous inequalities}
The slope conditions imply every homogeneous linear inequality in the negative logs that holds for all translated cube indicators at those times, allowing arbitrary dimensions and clocks.
Otherwise a vector violating the inequality could be realized in the limit. Homogeneity would give a finite violation.
For example, at times $1,2,3$ the middle transformed point lies on or above the chord joining the other two. Writing $s_i=-\log u(i)$ gives $2s_2\ge (5s_1+9s_3)/8$. Thus the inequality
\[
 u(2)\le u(1)^{5/16}u(3)^{9/16}
\]
is sharp in this sense, since one can realize limiting rates for which the two adjacent secant slopes agree.

\section{Three readings that cannot occur together}
For the rest of the paper allow the general finite model $u(t)=\langle f,e^{tQ}g\rangle$ of Section~\ref{scales}.
Here $f,g$ are nonnegative unit vectors and $Q$ is real symmetric negative semidefinite with nonnegative off-diagonal entries. This includes the cube measurements.
All decimals below denote exact rationals.

\begin{theorem}\label{three}
The readings $(0.28,0.402,0.42)$ at times $1,2,3$ pass the slope test of Corollary~\ref{slopes} for their negative logs. Each pair is attainable at its indicated times in the general finite model. Yet the first two imply $u(3)\ge0.445408$.
\end{theorem}
\begin{proof}
Write $(a,b,c)$ for the triple. After clearing denominators and exponentiating, the three strict slope comparisons follow by direct multiplication.
\[
 a^4<b^2,\qquad a^5c^9>b^{16},\qquad b^2>c^3 .
\]

For two readings $v,w$ at $t,s$ with $t<s$, the scalar generator $(\log v)/t$ gives second value $v^{s/t}$. The two-state chain with jump rate $-\log(1-2v)/(2t)$ and distinct endpoint states gives
\[
 u(s)=\bigl(1-(1-2v)^{s/t}\bigr)/2.
\]
For the three pairs the checks $v^s<w^t$ and $(1-2v)^s<(1-2w)^t$ are
\[
 \begin{array}{lll}
 a^2<b,&a^3<c,&b^3<c^2,\\
 0.44^2<0.196,&0.44^3<0.16,&0.196^3<0.16^2.
 \end{array}
\]
Thus $w$ lies between the two model values. Take the direct sum of the generators and scale both endpoint vectors in each summand by the square root of its mixture weight. This preserves the unit norms and realizes any convex combination.

For the obstruction let $P=e^Q$ and $H(x)=x^2-x^3/10-lx$ with $l=0.82192$.
On $[0,1]$ this polynomial is convex with minimum $m=H(0.44)=-0.1765632$ and maximum $M=H(1)=0.07808$.
The spectrum of $P$ lies in $(0,1]$. Polarization gives
\begin{align*}
 \langle f,H(P)g\rangle
 &\le \tfrac14\bigl(M\|f+g\|^2-m\|f-g\|^2\bigr)\\
 &=\tfrac12(M-m)+\tfrac12(M+m)\langle f,g\rangle\le\tfrac12(M-m),
\end{align*}
since $M+m<0$ and $\langle f,g\rangle\ge0$. Thus
\begin{equation}\label{obstruct}
 u(2)-u(3)/10-0.82192\,u(1)\le0.1273216.
\end{equation}
Inserting the first two values yields
$u(3)\ge 10(0.402-0.82192\cdot0.28-0.1273216)=0.445408$.
The inequality \eqref{obstruct} itself is sharp. The two-state model with $u(1)=0.28$ gives equality at $u(2)=0.4032$ and $u(3)=0.457408$.
\end{proof}

\newpage
\section{An exact range for two readings}
For $q>1$ put $r_0=q^{-1/(q-1)}$. Define $r_*$ by
\[
  q r_*^{q-1}+(q-1)r_*^q=1,\qquad 0<r_*<r_0.
\]
The left side increases strictly from zero to a value greater than one on $[0,r_0]$.
Set $a_0=(1-r_0)/2$, $a_*=(1-r_*)/2$ and $l_*=qr_*^{q-1}$.

\begin{theorem}\label{two}
In the general finite model, fix $t>0$ and $u(t)=a\in[a_0,1]$. The possible values of $u(qt)$ form the closed interval $[a^q,U_q(a)]$, where
\[
 U_q(a)=\begin{cases}
 [1-(1-2a)^q]/2,& a_0\le a\le a_*,\\
 1-l_*(1-a),& a_*\le a\le1 .
 \end{cases}
\]
Every point of the interval occurs in dimension at most four.
\end{theorem}
\begin{proof}
Since $a>0$, all positive-time measurements are positive by \cite[Theorem~1]{heat}.
For $F(x)=-\sqrt{x}\log u(\sqrt{x})$, nonnegative concavity gives $F(q^2t^2)\le q^2 F(t^2)$, by comparison with a chord from near zero.
This gives the lower bound $a^q$, attained by the scalar model.

For $r\in[r_*,r_0]$ let $l=qr^{q-1}$. On $[0,1]$ the function $x^q-lx$ has maximum $M=1-l\ge0$ and minimum $m=-(q-1)r^q$. Since $M+m\le0$, polarization as in Theorem~\ref{three}, now with $P=e^{tQ}$, gives
\[
  u(qt)\le la+(M-m)/2 .
\]
For $a_0\le a\le a_*$ take $r=1-2a$. The two-state model with first reading $a$ attains equality because the sum and difference of its endpoint vectors have eigenvalues $1$ and $r$ under $P$, respectively.
For $a\ge a_*$ take $r=r_*$. Then $M+m=0$ and the bound is the line joining the two-state point at $a_*$ to $(1,1)$.
Mixing that chain with the constant scalar model traces the line. A further mixture with the lower scalar model fills the interval in at most four dimensions.
\end{proof}
\noindent For $q=2$ the range starts at $a=1/4$ and the branches meet at $1-1/\sqrt2$.
The argument leaves the upper envelope below $a_0$ undetermined. The attainability statements in Theorems~\ref{three} and~\ref{two} use general finite models. They give no corresponding sufficiency test for exact cube probabilities.

\begingroup\small
\topic{Provenance and verification}
OpenAI Codex developed the mathematics and wrote this paper under Mack Grenfell's direction. There has been no human mathematical review or peer review.
Lean~4.37.1 checked \eqref{obstruct} and its numerical consequence $u(3)\ge0.445408$ from the finite matrix exponential. The profile classification, the constructions and the exact two-time range are written proofs.
\endgroup

\end{document}